\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newcommand{\D}{\mathbb D}
\newcommand{\tr}{\operatorname{tr}}
\title{All Spectral Limits of Exponentially Small Perturbations of a Jordan Block}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We classify the weak limits of the empirical spectra of a nilpotent Jordan block under a prescribed exponentially small operator-norm budget. A nontrivial probability measure is attainable exactly when all its positive complex moments vanish and it dominates the inner equilibrium charge of its filled support, scaled by the budget exponent. The same limits are attainable by a last-row perturbation and, separately, by a positive semidefinite perturbation of rank one and norm exactly equal to the budget. For bijective holomorphic changes of coordinates onto their images, the classification transports to upper-triangular Toeplitz matrices.
The two endpoint exponents are also classified for the Jordan block. The univalent-symbol extension concerns the positive finite exponent.
\end{abstract}
Let \(J_n\) have ones on its first superdiagonal and zeros elsewhere, and let \(\mu_X\) count eigenvalues of \(X\) with algebraic multiplicity and mass \(1/n\). All matrix norms without a subscript are Euclidean operator norms. For a compactly supported probability measure \(\mu\), use \(U_\mu(z)=\int\log|z-a|\,d\mu(a)\) and \(L(z)=\log|z|\). The filled support \(K\) is the complement of the unbounded component \(\Omega\) of \(\mathbb C\setminus\operatorname{supp}\mu\).

\begin{theorem}\label{main}
Suppose \(\epsilon_n>0\) and \(-n^{-1}\log\epsilon_n\to\tau\in(0,\infty)\). The weak limits of \(\mu_{J_n+E_n}\) with \(\|E_n\|\le\epsilon_n\) are the same with each of the following restrictions: no restriction on \(E_n\); only its last row may be nonzero; \(E_n\) is positive semidefinite of rank one with \(\|E_n\|=\epsilon_n\). The common class consists of \(\delta_0\) and the probability measures \(\mu\) with compact support in \(\D\) satisfying
\[
 \int z^j\,d\mu(z)=0\quad(j\ge1),\qquad \mu\ge\tau\lambda_K .
\]
Here \(h\) is the continuous function that is one on \(K\), zero on \(\mathbb C\setminus\D\), and harmonic between the two electrodes. Its inner charge is defined by
\(-\Delta h/(2\pi)=\lambda_K-\beta\), with \(\lambda_K,\beta\) positive and supported on the inner and outer boundaries, respectively. Subsequence limits give the same class. For real perturbations, in all three cases the class is additionally restricted by conjugation invariance.
\end{theorem}

\section{Condenser regularity}
Suppose \(\mu\ne\delta_0\) has the support and moment properties in the theorem. The logarithmic expansion gives \(U_\mu=L\) near infinity and by harmonic continuation throughout \(\Omega\setminus\{0\}\). Since a punctured connected planar domain is connected and \(U_\mu\) is harmonic on \(\Omega\), \(0\notin\Omega\).

For every \(b\in\partial K\), the connected unbounded set \(\Omega\) meets every circle centered at \(b\). By the reverse triangle inequality, the value of \(U_\mu\) on such a circle of radius \(r\) is bounded below by \(\int\log|r-|a-b||\,d\mu(a)\). For \(t>0\),
\[
 \frac1t\int_t^{2t}\log|r-d|\,dr\ge\log\max(t,d)-C
 \quad(d\ge0);
\]
for \(d/t\le4\) this is the uniform bound for the integral of a translated logarithm on \([1,2]\), and otherwise follows from \(d-2t\ge d/2\). If \(b=0\), subtracting \(\log t\) from the averaged inequality contradicts divergence of the right-hand side, since \(\mu\ne\delta_0\). Hence \(0\in\operatorname{int}K\). For other \(b\), Fatou's lemma with the displayed lower bound gives \(U_\mu(b)\le L(b)\) (subtract the integrable function \(\log|a-b|-C\), whose integrability follows from upper semicontinuity and \(U_\mu(b)\ge L(b)>-\infty\)). Thus \(U_\mu=L\) on \(\partial K\).

No circle of radius \(0<r<|b|\) centered at \(b\in\partial K\) can avoid \(K\): since it meets \(\Omega\) it would then be wholly in \(\Omega\), where \(U_\mu=L\), and the outward flux would simultaneously be zero and \(2\pi\mu(B(b,r))>0\). Here \(\partial K\subset\operatorname{supp}\mu\), and flux follows by integrating the elementary logarithmic kernel against \(\mu\) away from the circle.

Choose nested smooth compact neighborhoods \(K_m\) decreasing to \(K\) inside \(\D\), using regular levels of smooth approximations to distance. The Dirichlet solutions \(h_m\), extended to one on \(K_m\) and zero outside \(\D\), decrease by the maximum principle; the limit is harmonic between the electrodes and tends to zero at the outer boundary since \(0\le h_m\le h_1\). For the inner boundary fix \(b\in\partial K\) and \(r\) sufficiently small that \(r<|b|\) and \(B(b,4r)\subset\D\). There is a probability \(\eta\) on \(K\) whose radii about \(b\) are uniform in \([r/2,r]\): take weak limits of point choices at uniform radial grids. Then
\[
 V(z)=\int\log(3r/|z-a|)\,d\eta(a)
\]
is continuous (since \(\eta(B(z,t))\le4t/r\)), bounded above by a universal \(C\) on \(B(b,4r)\) (integrate the lower bound on distances by radial difference), at least \(\log(3/2)\) on \(B(b,r)\), and nonpositive on its outer comparison circle \(|z-b|=4r\). Comparing \(1-h_m\) with \(M_m(4r)(1-V/C)\), where \(M_m(s)=\sup_{B(b,s)}(1-h_m)\), gives \(M_m(r)\le(1-\log(3/2)/C)M_m(4r)\). Iteration proves continuity at \(b\). Uniqueness is by the maximum principle, and \(0<h<1\) in \(\Omega\cap\D\), which is connected: every point can be joined within it to an annulus around \(K\). The mean inequality shows \(h\) is superharmonic across \(\partial K\) since it attains its maximum there, and subharmonic across the unit circle since it attains its minimum there. Hence its Laplacian defines the stated charges. They have equal mass by a smooth test function equal to one near the compact support of \(h\).

\section{Necessity}
Put \(P_n(z)=\det(zI-J_n-E_n)=z^n+F_n(z)\). On \(|z|=1\), the resolvent of \(J_n\) has norm at most \(n\). Expanding \(\det(I-X)\) and bounding its exterior powers gives \(\|F_n\|_\infty\le (1+n\epsilon_n)^n-1=\exp(-\tau n+o(n))\) on that circle. Rouch\'e on each fixed circle with radius in \((e^{-\tau},1)\) yields support within \(|z|\le e^{-\tau}\) in the limit. A telescoping bound for the difference of powers of \(J_n+E_n\) and \(J_n\) proves the moment condition.

For a convergent subsequence write \(\mu\) for the limit, and assume it is not \(\delta_0\). Then \(n^{-1}\log|P_n|\to U_\mu\) in \(L^1_{\mathrm{loc}}\), and the upper limit as \((n,w)\to(\infty,z)\) is at most \(U_\mu(z)\). Indeed the logarithmic kernel capped from below at \(\log d\) is continuous, and its error integrated over every test disk is bounded by \(C d^2\), uniformly in the root, using polar integration. Define \(G_n=zP_n'-nP_n=zF_n'-nF_n\), and \(g(z)=\limsup_{n\to\infty,w\to z}n^{-1}\log|G_n(w)|\). Cauchy's estimate on fixed disks and then shrinking them gives \(g\le U_\mu\); the bounds for the coefficients of \(F_n\) give \(g\le\log^+|z|-\tau\). The upper limit is upper semicontinuous and subharmonic unless it is identically \(-\infty\): apply the disk mean inequality at representatives converging to the center and reverse Fatou, using the local uniform upper bounds. Thus, with \(W=U_\mu+\tau(h-1)\), the maximum principle on \(\Omega\cap\D\) gives \(g\le W\), from \(g\le U_\mu=L\) at the inner boundary and \(g\le-\tau\) at the outer boundary. The same inequality holds on the remaining sets by the two upper bounds.

In particular \(g<L\) on \(\Omega\). Since \((P_n/z^n)'=G_n/z^{n+1}\), the derivative is exponentially small on compact subsets of \(\Omega\). At a fixed far point \(P_n/z^n\to1\) by the coefficient bounds, and integration along fixed polygonal paths inside \(\Omega\) gives locally uniform convergence to one. If \(g(b)<L(b)\) at an inner boundary point \(b\), the same derivative bound holds in a small disk about \(b\) not containing zero, with a fixed strict margin. Integrating from a point of \(\Omega\) in that disk gives a fixed zero-free neighborhood of \(b\), contradicting \(b\in\operatorname{supp}\mu\). Consequently \(g=W=L\) on \(\partial K\). At each such point \(W\) inherits the sub-mean inequality from \(g\le W\) by contact. Elsewhere \(W\) is subharmonic, including near the unit circle where \(h\) is subharmonic and \(U_\mu\) harmonic. The distributional Laplacian of \(W\) is \(2\pi(\mu-\tau\lambda_K+\tau\beta)\). Its positivity gives the claimed inequality for the inner charge.

\section{Sufficiency at the stated exponent}
Assume the two measure conditions. Then \(W=U_\mu+\tau(h-1)\) is subharmonic: its distributional Laplacian is positive and its given upper semicontinuous representative equals the limit of its disk averages (this holds for logarithmic potentials, and the other summand is continuous). Its Riesz measure \(\nu=\mu-\tau\lambda_K+\tau\beta\) has mass one. The difference \(W-U_\nu\) is harmonic on the plane, and from its limit at infinity it equals \(-\tau\). We have \(W=U_\mu\) on \(K\), \(W\le L\) on \(\Omega\), and \(W\le-\tau\) on the closed unit disk by the maximum principle. Hence \(\partial K\), and therefore \(K\), is contained in \(|z|\le e^{-\tau}\), since \(W=L\) on \(\partial K\).

Fix \(s\in(e^{-\tau},1)\), \(d\in(0,1)\), and set
\[
 C=-\tau+\tfrac12\log s,\qquad
 K_s=sK,\quad W_s(z)=\log s+W(z/s),\quad T=(1-d)W_s+dC .
\]
The boundary values satisfy \(W_s=L\le-\tau+\log s<C\) on \(\partial K_s\). From continuity approaching on the exterior side, \(T>L+\gamma\) for some \(\gamma>0\) throughout a sufficiently thin exterior collar of \(K_s\). This uses continuity of \(h\) and \(U_\mu=L\) in \(\Omega\), not continuity of \(U_\mu\) on the interior. Take a smooth cutoff \(0\le\chi\le1\), zero on a neighborhood of \(K_s\) and one beyond the collar. Its derivative is supported strictly between \(K_s\) and the circle of radius \(s\); mollification of a cutoff in the distance to \(K_s\) suffices.

Write \(\nu_s\) for the image of \(\nu\) under multiplication by \(s\). Approximate the measure \((1-d)\nu_s\) weakly by \(\lfloor(1-d)n\rfloor\) points \(a_{j,n}\) of mass \(1/n\) on its support. Since
\(T=U_{(1-d)\nu_s}-(1-d)\tau+dC\), the polynomials
\[
 B_n(z)=\exp(n[-(1-d)\tau+dC])\prod_j(z-a_{j,n})
\]
satisfy \(n^{-1}\log|B_n|\to T\) in \(L^1_{\mathrm{loc}}\), and uniformly off \(\operatorname{supp}\nu_s\) on compact sets, by the truncated kernel argument. In particular the support of the cutoff derivative is uniformly separated from all these roots. Set
\[
 f_n(\zeta)=\bar\partial\chi(\zeta)\frac{\zeta^n}{B_n(\zeta)},\qquad
 C_n(z)=\frac1\pi\int_{\mathbb C}\frac{f_n(\zeta)}{z-\zeta}\,dA(\zeta),
 \qquad P_n=\chi z^n+B_n(1-C_n),
\]
where \(f_n\) is zero off the derivative support and \(\bar\partial=(\partial_x+i\partial_y)/2\). The collar bound gives \(\|f_n\|_\infty=O(e^{-\gamma n/2})\); integrating \(|z-\zeta|^{-1}\) over its fixed bounded support gives the same bound for \(\|C_n\|_\infty\). The fundamental solution identity \(\bar\partial(1/(\pi z))=\delta_0\) (from the Cauchy integral on a punctured disk) makes \(P_n\) entire. Its growth at infinity and \(\deg B_n<n\) make it a monic polynomial of degree \(n\). On \(|z|=1\), \(T=-\tau+(d/2)\log s<-\tau\), so \(\sup|P_n-z^n|\le\epsilon_n\) for all sufficiently large \(n\). If \(P_n-z^n=\sum_{j=0}^{n-1}c_jz^j\), the perturbation with last row \((-c_0,\ldots,-c_{n-1})\) has characteristic polynomial \(P_n\), and its norm is at most \(\epsilon_n\) by Parseval.

For fixed \(s,d\), the normalized logarithms of these \(P_n\) converge locally in \(L^1\) to \(V_{s,d}\), given by \(T\) on \(K_s\) and \(\max(T,L)\) off \(K_s\). On a neighborhood of \(K_s\) this follows from \(\chi=0\) and \(\|C_n\|_\infty\to0\); off it, the strict larger exponential term prevails where \(T\ne L\) and \(\chi=1\), and \(T\) strictly prevails throughout the transition region. The equality set off \(K_s\) has area zero: between \(K_s\) and the circle of radius \(s\), \(T-L\) is nonconstant harmonic on a connected domain, being positive in the collar and negative on that circle. On and outside the circle,
\[
 T-L=-(1-d)\tau+d(C-L)<0
\]
using \(s>e^{-\tau}\). For a formal \(L^1\) conclusion, the roots remain bounded by the determinant estimate already proved; every weakly convergent subsequence of root measures has \(L^1_{\rm loc}\) potential convergence, and the preceding almost-everywhere identification forces that limit to be \(V_{s,d}\).

Let \(U_s=\log s+U_\mu(z/s)\). On \(K_s\), \(U_s=W_s\); elsewhere \(U_s=L\) and \(W_s\le L\). Thus \(|V_{s,d}-U_s|\le d|C-W_s|\) almost everywhere. As \(s\uparrow1\), \(d\downarrow0\), these functions converge to \(U_\mu\) locally in \(L^1\), by continuity of translation and dilation in local \(L^1\) and the uniform bound on the scaled \(L^1\) norms. Diagonalize by choosing successive lower degree thresholds so that the budget holds and the \(L^1\) errors are small on successively larger test disks. Taking the distributional Laplacian gives weak convergence of the root measures to \(\mu\). The measure \(\delta_0\) is realized with the zero perturbation. In the conjugation-invariant case, choose \(\chi\) conjugation-invariant and the root grids in conjugate pairs, altering their number by at most one. All operations then preserve real coefficients. Necessity of conjugation invariance for real matrices is immediate.

For example, for rotation-invariant \(\mu\ne\delta_0\) with support of maximum radius \(\rho\), its filled support is the closed disk of radius \(\rho\). Its inner charge is uniform on the circle with mass \(1/\log(1/\rho)\) by the radial harmonic solution. Thus attainability is equivalent to \(0<\rho<1\) and \(a\log(1/\rho)\ge\tau\) for the outer-circle mass \(a\). More generally, at fixed admissible support and moments, the supremum of positive attainable exponents is the essential infimum with respect to \(\lambda_K\) of the density of the absolutely continuous part of \(\mu\) relative to \(\lambda_K\), with value zero if none are positive. A positive threshold is attained even for a prescribed subexponential budget factor.

\section{Positive rank one and the finite-dimensional cost}
For a monic polynomial \(Q\) of degree \(n\), put
\[
 A_Q(w)=\frac{1-w^nQ(1/w)}{w},\qquad \alpha=A_Q(0).
\]
If \(\alpha>0\), then \(Q\) is the characteristic polynomial of \(J_n+xx^*\) if and only if \(2\Re A_Q(w)\ge\alpha\) for all \(|w|=1\); in this case \(\|x\|_2^2=\alpha\). Indeed the determinant lemma gives \(A_Q=\sum_{k=0}^{n-1}(x^*J_n^kx)w^k\), and \(2\Re A_Q-\alpha\) is the square of the modulus of \(\sum_{j=0}^{n-1}x_{j+1}w^j\). Conversely any nonnegative trigonometric polynomial has such a factor: multiply by \(w^m\) for its true degree \(m\); the roots come in reciprocal conjugate pairs, and circle roots have even order by nonnegativity. An inside root of each pair and half the circle multiplicity define the factor, whose constant multiplier is fixed by equality at a nonroot. The case of a constant is immediate. Real input coefficients allow the selected roots and the factor to be conjugation-invariant.

Here is a uniform finite-dimensional estimate. Let \(E\) be any input with \(\|E\|\le\eta\), and \(Q(z)=\det((z-t)I-J_n-E)\), with \(t=(\alpha-\tr E)/n\), the unique trace-compatible translation. Write \(N_n=\|(I-J_n)^{-1}\|_*\), \(L_n=\|(I-J_n)^{-1}-I\|_*\), where \(*\) on a norm denotes the trace norm. As \(\alpha+\eta N_n\to0\),
\[
 \inf_{\|E\|\le\eta,\ |w|=1}\{2\Re A_Q(w)-\alpha\}
 =\alpha-2\eta L_n+O((\alpha+\eta N_n)^2).
\]
To see this, let \(R_t=((1-tw)I-wJ_n)^{-1}\) for \(|w|=1\). Since \(n|t|\le\alpha+n\eta\), its entries are uniformly bounded in this regime and its Hilbert--Schmidt norm is \(O(n)\). The resolvent identity yields \(\|R_t-R_0\|_*\le C|t|n^2\). Diagonal unitary conjugation gives \(\|R_0\|_*=N_n\) and \(\|R_0-I\|_*=L_n\). In
\[
 w^nQ(1/w)=(1-tw)^n\det(I-wR_tE)
\]
expand the scalar power and determinant. For the latter the error beyond the linear term is \(O(\|wR_tE\|_*^2 e^{\|wR_tE\|_*})\), since the sum of absolute products of \(k\) different singular values is at most \(\|wR_tE\|_*^k/k!\). Replacing \(R_t\) by \(R_0\) in the linear term costs \(O(\eta n^2|t|)\). These errors are \(O((\alpha+\eta N_n)^2)\) since \(N_n\ge n\). Thus \(A_Q(w)=\alpha+\tr((R_0-I)E)+O((\alpha+\eta N_n)^2)\). Trace/operator norm duality gives the displayed infimum, including the lower extremal direction by singular value decomposition. For real \(E\) the extremal direction can be chosen at \(w=1\), with real singular vectors.

One has \(L_n=N_{n-1}\) by deleting the zero first column and last row, and
\[
 N_n=\sum_{j=1}^n(2\sin((2j-1)\pi/(4n+2)))^{-1}
     =\frac{n}{\pi}\log n+O(n).
\]
For the sum, diagonalize \((I-J_n)^*(I-J_n)\) by vectors \(\cos((i-\tfrac12)\theta)\), using left ghost value \(v_0=v_1\) and right value \(v_{n+1}=0\). The eigenvalues are \(4\sin^2(\theta/2)\) for \(\theta=(2j-1)\pi/(2n+1)\); subtracting the reciprocal small-angle approximation leaves an \(O(n)\) error. In particular, when \(\eta>0\) and \(\eta n\log n\to0\), the infimum of the common positive output norm over all input translations is \((2+o(1))\eta L_n\): test \(\alpha=(2+\delta)\eta L_n\) for sufficiency and rule out every \(\alpha\le(2-\delta)\eta L_n\) for any fixed \(\delta>0\).

To finish Theorem~\ref{main}, run the last-row construction with budget \(\eta_n=\epsilon_n/n^3\), of unchanged exponent, and apply the estimate at \(\alpha=\epsilon_n>0\). Its right-hand side is \(\epsilon_n(1+o(1))>0\), and the trace translation is bounded by \(\epsilon_n/n+\eta_n\to0\). This works also for input zero and all sufficiently large \(n\); at finitely many other indices choose any rank-one positive perturbation of the required norm. This is a separate realization, not a perturbation required to have both forms.

\section{The endpoint budget exponents}
\begin{theorem}\label{endpoints}
Let \(\epsilon_n>0\) and \(\epsilon_n\to0\). If \(n^{-1}\log(1/\epsilon_n)\to0\), the realizable weak limits are exactly the probability measures on \(\overline{\D}\) with vanishing positive complex moments. If \(n^{-1}\log(1/\epsilon_n)\to+\infty\), the only realizable weak limit is \(\delta_0\). Both statements apply also to subsequential limits, last-row perturbations, and, separately, positive semidefinite rank-one perturbations of norm exactly \(\epsilon_n\). For real matrices the additional restriction is conjugation invariance.
\end{theorem}
\begin{proof}
For exponent zero, \(\|J_n+E_n\|\le1+\epsilon_n\) gives the support bound. For fixed \(j\), the telescoping identity for powers gives
\[
 \frac1n\big|\tr((J_n+E_n)^j)-\tr(J_n^j)\big|
 \le j\epsilon_n(1+\epsilon_n)^{j-1}\longrightarrow0.
\]
The trace of \(J_n^j\) is zero, so every weak limit has all the stated moments.

For sufficiency fix a target \(\mu\) with these properties. For \(0<s<1\) and \(0<d<1\), write \(S_s(z)=sz\) and let \(\sigma_s\) be uniform probability on \(|z|=s\). Then
\[
 \mu_{s,d}=(1-d)(S_s)_*\mu+d\sigma_s
\]
has all the required moments and its filled support is the disk of radius \(s\). Its inner charge is \(\sigma_s/\log(1/s)\). Thus it satisfies the measure criterion at the positive exponent \(d\log(1/s)\). For fixed \(s,d\), Theorem~\ref{main} realizes \(\mu_{s,d}\) by perturbing only the last row, with norm at most \(\exp(-nd\log(1/s))\). This bound is eventually below the given \(\epsilon_n\). Choose \(s\uparrow1\) and \(d\downarrow0\) along a countable sequence, and use the approximants for successive ranges of \(n\), choosing each lower endpoint large enough for the budget and for the weak distance to its target to be smaller than the reciprocal of the range index. Since \(\mu_{s,d}\Rightarrow\mu\), this gives the desired full sequence. If \(\mu\) is conjugation-invariant, all intermediate targets are invariant, so use the real last-row constructions.

For exponent \(+\infty\) the bound \(\sup_{|z|=1}|P_n-z^n|\le(1+n\epsilon_n)^n-1\) is eventually smaller than \(r^n\) for each fixed \(0<r<1\). By the maximum principle and Rouch\'e, every eigenvalue eventually lies in \(|z|<r\). The zero perturbation gives last-row sufficiency, including for real matrices.

Finally, in either regime the smaller budget \(\eta_n=\epsilon_n/n^3\) has the same exponent, including the endpoints. Apply the last-row constructions at this smaller budget and use the positive rank-one translation estimate with \(\alpha=\epsilon_n\). Because \(\eta_n N_n=o(\epsilon_n)\) and \(\epsilon_n\to0\), the uniform inequality has positive margin \(\epsilon_n(1+o(1))\). The trace-compatible translation is \(o(1)\). Real input allows real output by the same factorization. Necessity for this class is inherited from unrestricted perturbations, and the necessity arguments also apply on subsequences.
\end{proof}

In the positive finite exponent regime the limiting support bound \(|z|\le e^{-\tau}\) is rigid at equality. Indeed, if the filled support reaches \(|z|=e^{-\tau}\), its farthest point belongs to \(\partial K\). There \(W=L=-\tau\), attaining the disk maximum of the subharmonic \(W\), so \(W\) is constant on \(\D\). Thus \(\partial K\subseteq\{|z|=e^{-\tau}\}\) and \(0\in\operatorname{int}K\), which force \(K\) to be the whole closed disk of that radius. The identity \(\Delta W=0\) in \(\D\) then forces \(\mu=\tau\lambda_K=\sigma_{e^{-\tau}}\); conversely that circle law is realized by Theorem~\ref{main}.

\section{A univalent Toeplitz extension}
\begin{theorem}
Let \(f\) be holomorphic and injective on \(\D\). With the same budgets as Theorem~\ref{main}, the weak limits of \(\mu_{f(J_n)+E_n}\) are exactly the images under \(f\) of the class in that theorem. The upper-triangular Toeplitz matrix \(f(J_n)\) is defined by the Taylor polynomial of degree \(n-1\). Sufficiency requires only first-column perturbations. The same class is obtained from subsequences.
\end{theorem}
First assume \(f\) is injective in a neighborhood of \(\overline{\D}\). Choose \(1<r'<r\) sufficiently close to one and let \(\Gamma=f(\{|z|=r\})\). If \(\zeta\) is on or outside \(\Gamma\), \((\zeta-f(w))^{-1}\) is holomorphic and uniformly bounded for \(|w|\le r'\), since this smaller image is a compact subset inside \(\Gamma\). Its Taylor coefficients are absolutely summable uniformly. Thus \((\zeta I-f(J_n))^{-1}\) is uniformly bounded on and outside \(\Gamma\); for small perturbations there are no eigenvalues there by the Neumann lemma. Holomorphic calculus for \(g=f^{-1}\) on the image, via the contour \(\Gamma\) and the resolvent identity, gives
\[
 \|g(f(J_n)+E_n)-J_n\|\le C_f\|E_n\|.
\]
Eigenvalues, with multiplicities, obey spectral mapping. The necessary part follows from Theorem~\ref{main}; for subsequences one may extract a further subsequence for the bounded spectra in the inverse coordinates.

For sufficiency, let \(\|H\|\le\eta\) and \(Y=f(J_n+H)\). A fixed circular contour of radius slightly bigger than one in the holomorphy domain gives \(\|Y-f(J_n)\|\le C_f\eta\). For \(|z|=1\),
\(\|(f(z)I-f(J_n))^{-1}\|\le C_f n\): use the Taylor coefficients of the uniformly holomorphic difference quotient \((z-w)/(f(z)-f(w))\) on \(|w|\le r'\), times the geometric-series bound for the resolvent of \(J_n\). Consequently
\[
 G(\zeta)=1-\det(\zeta I-Y)/(\zeta-f(0))^n
\]
satisfies \(\sup_{|z|=1}|G(f(z))|\le C_f n^2\eta\) whenever \(n^2\eta\) is small, by expanding the determinant as in the necessity proof. This rational function vanishes at infinity and has only the pole at \(f(0)\) of order at most \(n\). It equals \(e_1^{\mathsf T}(\zeta I-f(J_n))^{-1}x\) for a unique \(x\): the coefficient matrix for the powers of the pole is triangular with nonzero diagonal \(1,f'(0),\ldots,f'(0)^{n-1}\), by the nilpotent Taylor expansion. Rather than invert this matrix for a norm estimate, holomorphic calculus gives
\[
 x_{j+1}=e_1^{\mathsf T}J_n^jx
 =\frac1{2\pi i}\int_{|z|=1}z^jG(f(z))f'(z)\,dz,\quad 0\le j<n .
\]
Bessel's inequality gives \(\|x\|_2\le C_f n^2\eta\). By the determinant lemma \(f(J_n)+xe_1^{\mathsf T}\) has exactly the spectrum of \(Y\). Dividing the Jordan budget by \(C_f n^2\) does not alter its exponent, so the construction realizes every asserted image.

To remove the extra boundary hypothesis, let \(f_s(z)=f(sz)\) and \(D_s=\operatorname{diag}(1,s,\ldots,s^{n-1})\) for \(s<1\). Conjugating by \(D_s^{-1}\) on the left and \(D_s\) on the right sends \(f(J_n)\) to \(f_s(J_n)\) and costs at most \(s^{-(n-1)}\) in perturbation norm. For necessity take \(s=s_n\uparrow1\) sufficiently slowly that the preceding calculus constants are \(\exp(o(n))\) and the Neumann smallness hypotheses hold. More precisely use fixed \(s_j\uparrow1\), \(s_j>e^{-\tau}\), for successive ranges \(N_j\le n<N_{j+1}\), choosing \(N_j\) large enough for the hypotheses and constants bounded by \(e^{n/j}\) on the entire range. The inverse-coordinate spectra then come from Jordan perturbations of exponent \(\tau\), eventually in a fixed compact subdisk. Extract weakly convergent subsequences there and use \(f_{s_n}\to f\) uniformly on that subdisk. For sufficiency use each fixed \(s\) and its first-column perturbations to realize \((f_s)_*\mu\); reversing the similarity sends \(xe_1^{\mathsf T}\) to \((D_s x)e_1^{\mathsf T}\) and does not increase its norm. Now diagonalize in \(s\uparrow1\), using weak convergence of \((f_s)_*\mu\to f_*\mu\) on the support disk \(|z|\le e^{-\tau}\).

\section*{Context and scope}
Fixed-width perturbations of Jordan blocks already exhibit circular spectral concentration \cite{DH}. Classical balayage for asymptotically extremal polynomials explains why exterior potentials and moments are related \cite{SS}; the charge in Theorem~\ref{main} is instead prescribed by the support of the target measure and gives a measure inequality as a necessary and sufficient condition. Results for random perturbations of Toeplitz matrices, such as \cite{Basak}, identify particular limiting laws rather than all laws attainable by deterministic choices. This work is motivated by the log-determinant curvature and normalized-potential operations in \cite[Proposition 58.2, Theorem 67.1, Corollary 67.2]{SAC}, but does not assume any arithmetic comparison theorem. The classification here concerns a single Jordan block and injective Toeplitz symbols; it does not address general block mixtures or non-injective symbols.

\noindent AI assistance was used.
\end{document}